\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.00in,top=.93in,bottom=.94in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,graphicx,xcolor,microtype}
\usepackage{tikz}
\usepackage[colorlinks=true]{hyperref}
\definecolor{ink}{RGB}{23,55,75}
\hypersetup{linkcolor=ink,citecolor=ink,urlcolor=ink,
 pdftitle={Elementary proofs for independent triples and four-sets in clique-free graphs}}
\newtheoremstyle{result}{8pt}{8pt}{\itshape}{}{\bfseries}{.}{.45em}{}
\theoremstyle{result}\newtheorem{theorem}{Theorem}

\newtheorem{lemma}{Lemma}
\newcommand{\E}{\mathbb E}

\newcommand{\ind}{\mathbf 1}
\newcommand{\dd}{\,d\mu}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{DOI}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\numberwithin{equation}{section}
\begin{document}
\begin{center}
{\LARGE\bfseries Elementary proofs for independent triples\\[2pt]
and four-sets in clique-free graphs\par}
\vspace{.47em}
{\small Research manuscript for Proofs and People \(\,\cdot\,\) November 2026}
\end{center}
\par\medskip{\small\noindent\textbf{Offered by Jonathan A. Noel, University of Victoria.} I am giving this draft away under \href{https://creativecommons.org/publicdomain/zero/1.0/}{\underline{CC0}}. If you check, develop and write up the proof, you are welcome to publish the resulting paper under your own names. A personal acknowledgement to me is optional. Please visit \href{https://proofsandpeople.org/\#P000059}{\underline{Proofs and People project P000059}} to join the team or volunteer to coordinate it.\par}\medskip

\begin{abstract}
How few independent triples can a \(K_4\)-free graph contain? How few independent four-sets can a triangle-free graph contain? Das, Huang, Ma, Naves and Sudakov and, independently, Pikhurko and Vaughan answered both questions using flag algebras. We give elementary proofs of the exact results for all sufficiently large orders, including the extremal graphs. For four-sets the proof counts an induced matching and uses Mantel's inequality twice. For triples it counts a triangle with an isolated vertex and then changes the vertex weights to find an independent set meeting every triangle.
\end{abstract}

\section{Two questions of Erd\H{o}s}
An independent set in \(G\) is a clique in its complement. In 1962 Erd\H{o}s asked for the minimum number of \(k\)-cliques in an \(n\)-vertex graph with independence number less than \(\ell\). He suggested that, for large \(n\), a union of \(\ell-1\) cliques of nearly equal orders might attain the minimum. In particular, he singled out the conjecture that a graph on \(3m\) vertices with no independent four-set must contain at least \(3\binom m3\) triangles \cite[p.~461]{erdos}. In the complementary language used here, his candidate is the balanced complete \((\ell-1)\)-partite graph.

Let \(i_k(G)\) be the number of independent \(k\)-element subsets of \(V(G)\). The first of the following answers agrees with Erd\H{o}s's prediction.
\begin{theorem}[Independent triples]\label{thm:triples}
For all sufficiently large \(n\), the minimum of \(i_3(G)\) over the \(n\)-vertex \(K_4\)-free graphs is
\[
 \sum_{j=0}^2\binom{\lfloor(n+j)/3\rfloor}{3}.
\]
The extremizers are precisely the spanning subgraphs of a balanced complete tripartite graph in which every independent triple is contained in a single part.
\end{theorem}
The qualification about subgraphs is necessary. Deleting one edge between two parts leaves the triple count unchanged. Dividing by \(\binom n3\), the limiting minimum is \(1/9\), the probability that three independent uniform choices among three parts all give the same part.

Nikiforov \cite{nik01} found a different answer for four-sets. In a \emph{blow-up of the pentagon} replace vertex \(i\) of \(C_5\) by an independent set \(A_i\), and join all vertices in \(A_i\) to all vertices in \(A_{i+1}\), with indices modulo five. Every independent set lies in one part or in two nonconsecutive parts. Giving the five parts equal weight, four samples are independent with probability
\[
 5(2/5)^4-5(1/5)^4=3/25.
\]
The subtracted terms correct for the sets supported on just one part. Two equally weighted independent parts would instead give \(2(1/2)^4=1/8\).

\newpage
\begin{theorem}[Independent four-sets]\label{thm:four}
For all sufficiently large \(n\), there is a unique \(n\)-vertex triangle-free graph minimizing \(i_4(G)\), up to isomorphism. It is a blow-up of the pentagon. Write \(n=5m+r\). In cyclic \emph{edge} order its part sizes \(a_0,\ldots,a_4\) are \(m\) plus the row of the following table.
\[
\begin{array}{c|rrrrr}
r & a_0-m & a_1-m & a_2-m & a_3-m & a_4-m\\ \hline
0&0&0&0&0&0\\
1&1&1&0&-1&0\\
2&0&1&1&0&0\\
3&1&1&0&0&1\\
4&1&2&1&0&0
\end{array}
\]
The exact minimum is \(\displaystyle\sum_{i=0}^4
\left[\binom{a_{i-1}+a_{i+1}}4-\binom{a_i}4\right]\).
\end{theorem}
The sharp densities and the tripartite and pentagon structures for large finite extremizers were established independently by Das, Huang, Ma, Naves and Sudakov \cite[Theorems 1.1--1.2]{dhmns} and Pikhurko and Vaughan \cite[Theorems 1--3]{pv}. Both proofs use Razborov's flag algebras \cite{razborov} to obtain the density bounds and then use stability to deduce exact results. The part sizes in Theorem~\ref{thm:four} were determined by Das et al.\ \cite[Lemma 4.8 and Appendix B]{dhmns}. There is also an important elementary precursor for four-sets. After giving the pentagon construction, Nikiforov \cite[Theorem 1]{nik05} obtained the matching asymptotic lower bound under an almost-regularity assumption, using identities among small subgraph counts and degrees.

We begin with four-sets. The calculation in Section~\ref{sec:four} gives control of the degrees in an arbitrary triangle-free graph. A pentagon on typical vertices then determines where all the other vertices must go. For triples the main issue is to find an independent set \(I\) whose removal destroys every triangle. Once such an \(I\) is found, the problem on its complement reduces to the triangle-free triple problem of Goodman and Lorden \cite{goodman,lorden}. Section~\ref{sec:trip} finds \(I\) by combining two counts of a four-vertex graph with a weighted version of Lyle's argument \cite{lyle}. No semidefinite certificate or computer calculation enters either proof.

\section{Sampling, cloning, and two elementary bounds}\label{sec:tools}
All graphs are finite, simple and loopless. Give each vertex mass \(1/n\), and let \(\mu(S)=|S|/n\). Independent samples are drawn \emph{with replacement}. Equal samples are nonadjacent. We write \(I_k\) for the probability that \(k\) samples are pairwise nonadjacent, and \(I_k(x)\) for this probability when the first sample is fixed at \(x\). Sampling without replacement gives \(i_k(G)/\binom nk\). The absolute difference from \(I_k\) is at most \(\binom{k}{2}/n\), the union bound on a collision. Integrals against \(\mu\) are just normalized finite sums. Counts inside a vertex subset always use the original measure unless another measure is specified.

\begin{lemma}[Cloning a vertex]\label{lem:clone}
If \(G\) minimizes \(i_k\) among \(n\)-vertex \(K_s\)-free graphs for fixed \(k,s\), then \(I_k(x)=I_k+O_k(1/n)\) uniformly in \(x\).
\end{lemma}
\begin{proof}
Let \(L_x\) count the independent \(k\)-sets containing \(x\), and fix \(y\ne x\). Delete \(x\), then give its replacement the same neighbors as \(y\), keeping the replacement nonadjacent to \(y\). Any clique containing the replacement can use \(y\) in its place, so the graph remains \(K_s\)-free. The sets avoiding \(x\) have not changed. Among sets containing the replacement and avoiding \(y\), there is a bijection with the original independent \(k\)-sets containing \(y\) and avoiding \(x\). At most \(\binom{n-2}{k-2}\) further sets contain both positions. Extremality gives \(L_x\le L_y+\binom{n-2}{k-2}\). Exchanging \(x,y\) gives the reverse bound. In the rooted sample, distinct tuples contribute \((k-1)!\,L_x/n^{k-1}\), and tuples with a collision have mass \(O_k(1/n)\). Thus any two rooted probabilities differ by \(O_k(1/n)\). Their average is \(I_k\).
\end{proof}
Cloning is the vertex operation in Zykov's symmetrization \cite{zykov}. In this problem the comparison of two rooted counts is exactly Claim~22 of Pikhurko and Vaughan \cite{pv}, applied to the complementary graph.

\begin{lemma}[Two consequences of triangle-freeness]\label{lem:tools}
\begin{enumerate}
\item If a triangle-free graph carries nonnegative vertex weights of total mass \(w\), its ordered edge mass is at most \(w^2/2\).
\item If \(C\) is a shortest odd cycle in a triangle-free graph, every vertex has at most two neighbors on \(C\). In particular, a triangle-free graph of order \(m\) and minimum degree greater than \(2m/5\) is bipartite.
\end{enumerate}
\end{lemma}
\begin{proof}
For the first statement let \(k_x\) denote the mass of \(N(x)\) and \(e=\int k_x\) the ordered edge mass, using the given weights. If \(xy\) is an edge, its ends have disjoint neighborhoods, so \(k_x+k_y\le w\). Integrating over ordered edges gives \(2\int k_x^2\le we\). Cauchy--Schwarz gives \(e^2\le w\int k_x^2\), which proves the claim, including \(e=0\). This is weighted Mantel \cite{mantel}, also the triangle-free instance of Motzkin and Straus \cite{ms}.

For the second statement a chord would split \(C\) into two cycles, one of them shorter and odd. Thus vertices on \(C\) have exactly two neighbors there. If an outside vertex had at least three neighbors on \(C\), the gaps between successive neighbors would all have length at least two. Their sum is odd, so some gap is odd and has length at most \(|C|-4\). That arc and the two edges to the outside vertex form a shorter odd cycle. Summing degrees around \(C\) now gives \(|C|\delta\le 2m\). Since \(|C|\ge5\), this proves the final assertion, the triangle-free case of the minimum-degree theorem of Andr\'asfai, Erd\H{o}s and S\'os \cite{aes}.
\end{proof}

\section{Four-sets in a triangle-free graph}\label{sec:four}
Let \(A(x,y)\) be the adjacency indicator, let \(d_x=\mu(N(x))\), and put \(p=\E d_x\) and \(m_j=\E d_x^j\). We also use the following two counts.
\[
 P=\E_{x,y} A(x,y)d_xd_y,\qquad
 C=\E_{x,y,z,w} A(x,y)A(y,z)A(z,w)A(w,x).
\]
They count a specified path of length three and a specified four-cycle on labelled positions, respectively. For \(P\), condition on the images \(x,y\) of the middle edge. Write \(D\) for the probability that the induced edges on four labelled positions are \emph{exactly} \(12\) and \(34\). Thus \(3D\) is the probability of any induced matching of size two.

\subsection{An inequality which forces the degrees}
We claim that
\begin{equation}\label{eq:fourdensity}
 I_4-\frac3{25}\ \ge\
 \E\!\left[\left(\frac52-4d_x\right)\left(d_x-\frac25\right)^2\right]
 +\frac32D .
\end{equation}
Das et al.\ \cite[Corollary 4.5]{dhmns} also show that near equality makes induced matchings rare and forces most degrees close to \(2n/5\). In their complementary convention the induced matching is an induced \(C_4\). The same four-vertex graph already appears implicitly in Nikiforov \cite[Lemma 5]{nik05}. In his graph, the gap between the number of pairs and the number of edges in the common neighborhood of a nonedge counts the induced four-cycles having that nonedge as a diagonal. Summing counts each such cycle twice. We keep the matching contribution explicit and use the signed deviations of the degrees to prove \eqref{eq:fourdensity}.

First expand the indicator that none of the six pairs of positions is an edge. The one-edge terms contribute \(-6p\). Among the two-edge terms there are three disjoint pairs and twelve adjacent pairs. Among the three-edge terms only the four stars and the twelve paths can occur, since a triangle has probability zero. Among the four-edge terms only the three four-cycles survive. Every graph on four vertices with five edges contains a triangle. Independence of the samples, including when positions happen to coincide, therefore gives
\begin{equation}\label{eq:fourie}
 I_4=1-6p+3p^2+12m_2-4m_3-12P+3C .
\end{equation}
For \(D\), first require the edges \(12,34\), an event of probability \(p^2\). Each of the four possible cross edges turns these two edges into a path. Two cross edges can occur together only if they complete a four-cycle, in one of two ways. Consequently
\begin{equation}\label{eq:match}
 D=p^2-4P+2C .
\end{equation}
Use \eqref{eq:match} to eliminate \(C\) from \eqref{eq:fourie}. The result is
\[
 I_4=1-6p+\tfrac32p^2+12m_2-4m_3-6P+\tfrac32D.
\]
Put \(u_x=d_x-2/5\). In expanding \(P\), use \(\E A(x,y)u_x=\E d_xu_x\). After collecting powers of \(u\), the constant is \(3/25\) and the linear terms cancel. The remaining identity is
\begin{equation}\label{eq:fourcenter}
 I_4-\tfrac3{25}=
 \tfrac32(\E u)^2+\E[(\tfrac{12}{5}-4u)u^2]
 -6\E_{x,y}A(x,y)u_xu_y+\tfrac32D .
\end{equation}

The only term of uncertain sign which involves two vertices is the last expectation. Split \(u=u_+-u_-\) into its positive and negative parts. Put \(a=\E u_+\) and \(b=\E u_-\). In the expectation \(\E Au_xu_y\), opposite signs give nonpositive contributions. For the two same-sign contributions apply weighted Mantel (Lemma~\ref{lem:tools}) to the vertex weights \(u_+(x)/n\) and \(u_-(x)/n\). This gives
\[
 \E Au_xu_y\le (a^2+b^2)/2.
\]
Since \(a-b=\E u\) and \(a+b=\E |u|\), the combination of the two nonlocal terms in \eqref{eq:fourcenter} is at least
\[
 \tfrac32(a-b)^2-3(a^2+b^2)
 =-\tfrac32(a+b)^2\ \ge\ -\tfrac32\E u^2.
\]
Substitution gives \eqref{eq:fourdensity}, since \(12/5-4u-3/2=5/2-4d_x\).

In a triangle-free graph, the whole neighborhood of any vertex is independent. If \(\max_x d_x\ge3/5\), four samples in that neighborhood give \(I_4\ge(3/5)^4=81/625>3/25\). Otherwise the coefficient \(5/2-4d_x\) is at least \(1/10\) everywhere. We obtain both the claimed density and the control needed below.

\subsection{Finding five large parts}
Let \(G\) range over a sequence of extremizers of increasing order \(n\). The pentagon construction, with part sizes \(n/5+O(1)\), and the collision bound give \(I_4\le3/25+O(1/n)\). For large \(n\), the preceding neighborhood bound excludes \(d_x\ge3/5\). Equation~\eqref{eq:fourdensity} gives
\[
 \E(d_x-2/5)^2=O(1/n).
\]
Delete the vertices with \(|d_x-2/5|>n^{-1/4}\). There are \(O(\sqrt n)\) of them, by the displayed bound. In the remaining set \(T\), all degrees, measured as ordinary numbers of neighbors in \(T\), are \((2/5+o(1))n\), uniformly. The graph on \(T\) is nonbipartite. Indeed, two independent parts of masses \(a,b\) with \(a+b=1-o(1)\) would give \(I_4\ge a^4+b^4\ge (a+b)^4/8=1/8-o(1)\).

Take a shortest odd cycle in \(G[T]\). By Lemma~\ref{lem:tools} it has length at most \(2|T|/\delta(G[T])<7\) for large \(n\). It is therefore a pentagon, with corners \(v_0,\ldots,v_4\) in cyclic order. Every vertex of \(G\) has at most two neighbors among the five, since its neighbors on a pentagon must be independent. The five full degrees sum to \((2+o(1))n\), so all but \(o(n)\) vertices see exactly two corners. Their two neighbors are \(v_{i-1},v_{i+1}\) for a unique \(i\). Put such a vertex in \(V_i\). In particular \(v_i\in V_i\).

Two vertices in the same class, or in two classes at cyclic distance two, share a corner and hence cannot be adjacent. If \(h_i=|V_i|\), counting neighbors of \(v_j\) gives
\[
 h_{j-1}+h_{j+1}=2n/5+o(n).
\]
Subtract the equation at \(j+2\) from the one at \(j\) to get \(h_{j-1}-h_{j+3}=o(n)\). These are consecutive indices modulo five. The five sizes therefore differ by \(o(n)\), and their sum is \(n-o(n)\), so each is \(n/5+o(n)\). The total edge count is \(n^2/5+o(n^2)\), by the degree bound in mean square. Edges incident with vertices outside the five classes contribute \(o(n^2)\), and the five permitted pairs of classes have capacity \(\sum h_i h_{i+1}=n^2/5+o(n^2)\). Thus only \(o(n^2)\) edges between consecutive classes are missing.

\subsection{Placing every vertex}
The preceding argument gives five classes containing almost every vertex. We use the cloning comparison of Pikhurko and Vaughan \cite[Claim 22]{pv} to place the remaining vertices. Both original papers also recover pentagon classes from neighborhood patterns \cite[Section 4.2]{dhmns}, \cite[Section 4.1]{pv}. Write \(H\) for the number of missing edges among consecutive classes; thus \(H=o(n^2)\). Fix a vertex \(x\) anywhere in \(G\). Two consecutive classes cannot both contain more than \(\sqrt{H}\) neighbors of \(x\), since every pair across these two neighborhoods would have to be a missing edge. The classes exceeding this threshold are an independent subset of the index pentagon. Each such subset, even if it is empty or a singleton, is contained in some pair \(V_{i-1},V_{i+1}\). Choose such an \(i\). Outside this pair, \(x\) has at most \(3\sqrt H=o(n)\) neighbors in the five classes.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[every node/.style={font=\small},baseline=(current bounding box.center)]
\foreach \j/\xx/\yy in {0/0/1.24,1/1.18/.38,2/.73/-1,3/-.73/-1,4/-1.18/.38}
  \coordinate (v\j) at (\xx,\yy);
\draw[thick,ink] (v0)--(v1)--(v2)--(v3)--(v4)--cycle;
\draw[densely dashed,gray] (v0)--(v2) (v0)--(v3);
\foreach \j in {0,2,3} \node[circle,draw=ink,thick,fill=white,inner sep=2.0pt] at (v\j) {\(V_{\j}\)};
\foreach \j in {1,4} \node[circle,draw=ink,thick,fill=ink,text=white,inner sep=2.0pt] at (v\j) {\(V_{\j}\)};
\end{tikzpicture}
\caption{The choice \(i=0\). Solid lines indicate the permitted edge pairs of classes. The two dark classes can contain many neighbors of \(x\). Each dashed line marks an independent union of two light classes, giving a supply of independent triples among the nonneighbors of \(x\).}
\label{fig:five}
\end{figure}

Consider independent four-tuples rooted at \(x\), or equivalently independent triples in its nonneighbors. The unions \(V_i\cup V_{i+2}\) and \(V_i\cup V_{i-2}\) are independent. Remove the neighbors of \(x\) from each. The remaining unions both have mass \(2/5+o(1)\) and their intersection has mass \(1/5+o(1)\), uniformly in \(x\). Counting triples in their union of triple events gives a contribution at least
\[
 2(2/5)^3-(1/5)^3-o(1)=3/25-o(1).
\]
The count uses two families of triples because \(V_{i+2}\) and \(V_{i-2}\) can have edges between them. If \(x\) also misses a set of \(\eta n\) vertices in \(V_{i-1}\) or in \(V_{i+1}\), three samples in that set give another, disjoint contribution of \(\eta^3\). Lemma~\ref{lem:clone} gives \(I_4(x)\le3/25+O(1/n)\) uniformly. It follows that \(x\) sees all but \(o(n)\) vertices of \emph{each} of \(V_{i-1},V_{i+1}\), with a uniform error. Assign \(x\) type \(i\).

If \(x\) already belonged to \(V_j\), its neighbors in the five classes were confined to \(V_{j-1},V_{j+1}\). Both favored classes for its new type have \(n/5+o(n)\) vertices, so the favored pair must be precisely this pair and \(i=j\). The resulting classes \(A_j\) therefore still have sizes \(n/5+o(n)\). Two vertices of the same type, or of types at cyclic distance two, see almost all of a common \(V_j\), and so share a neighbor. They cannot be adjacent. All edges of \(G\) are thus allowed by the pentagon.

Finally, if an allowed edge between \(A_i\) and \(A_{i+1}\) is absent, adding it preserves triangle-freeness. Its ends and any two distinct vertices of \(A_{i+3}\) formed an independent four-set before the addition. This strictly decreases \(i_4(G)\), contradicting extremality. Thus \(G\) is a complete blow-up of \(C_5\).

\subsection{Why the integer part sizes take these values}
Write \(a_i=|A_i|\). The useful integer variables are the five degrees in the blow-up,
\[
 y_i=a_{i-1}+a_{i+1},\qquad
 \sum_i y_i=2n,\qquad a_{i+3}=n-y_i-y_{i+1}.
\]
These are the pair sums used by Das et al.\ \cite[Lemma 4.8]{dhmns}, written in edge order. Conversely any integer \(y\) of sum \(2n\) sufficiently close to \((2n/5,\ldots,2n/5)\) recovers positive integer sizes by the last identity. Their sum is \(5n-2\sum_i y_i=n\), and the recovered \(a_{i-1}+a_{i+1}\) equals \(2n-\sum_{j\ne i}y_j=y_i\).

Put \(B(x)=x(x-1)(x-2)(x-3)/24\). Every independent four-set is contained in \(A_{i-1}\cup A_{i+1}\) for some \(i\). We count those using two parts once and those contained in a single part twice. Hence the quantity to minimize is
\[
 g(y)=\sum_i\bigl[B(y_i)-B(n-y_i-y_{i+1})\bigr].
\]
Write \(t=2n/5\), \(z_i=y_i-t\) and \(L=\max_i|z_i|\). We know \(\sum_i z_i=0\) and \(L=o(n)\) for minimizers. In the Taylor expansion about \(y=(t,\ldots,t)\), the linear terms sum to zero. Since \(B''(x)/2=x^2/4+O(x+1)\), the leading quadratic term is
\[
 \frac{n^2}{100}\left(4\sum_i z_i^2-\sum_i(z_i+z_{i+1})^2\right)
 =\frac{n^2}{100}\sum_i(z_i-z_{i+1})^2.
\]
The error is \(O(n+nL+L^2)\sum_i z_i^2\). Its three terms bound respectively the lower-order quadratic, cubic and quartic contributions, using \(B'''(x)=O(n)\) at both expansion points. To compare the error with the displayed term, let \(E(y)=\sum_i(y_i-y_{i+1})^2\). Each \(z_i\) is the mean of the five differences \(z_i-z_j\). Each such difference telescopes over at most four consecutive edges, so \(|z_i-z_j|^2\le4E(y)\). In particular \(\sum_i z_i^2\le20E(y)\). Along any sequence with \(L=o(n)\),
\begin{equation}\label{eq:round}
 g(y)-g(t,\ldots,t)=\frac{n^2}{100}\bigl(1+o(1)\bigr)E(y).
\end{equation}
When \(E=0\) both sides vanish exactly.

If \(5\mid n\), the constant integer tuple has energy zero. Equation~\eqref{eq:round} excludes every other candidate minimizer for large \(n\). Otherwise the cyclic integer differences sum to zero and are not all zero, so \(E\ge2\). Energy two means that precisely one difference is \(1\) and one is \(-1\). Thus each \(y_i\) is \(\lfloor2n/5\rfloor\) or \(\lceil2n/5\rceil\), with the larger entries forming one consecutive block. Its length is fixed by \(\sum_i y_i=2n\). This candidate is feasible by the inverse formula and has \(L\le1\). An integer tuple of larger energy has \(E\ge3\), and \eqref{eq:round}, applied both to a putative minimizer and to the block candidate, rules it out for large \(n\). The block is unique up to rotation. Starting it at \(i=0\) and using \(a_{i+3}=n-y_i-y_{i+1}\) gives precisely the five rows of Theorem~\ref{thm:four}. \hfill\(\square\)

\section{Triples in a \texorpdfstring{\(K_4\)}{K4}-free graph}\label{sec:trip}
Let \(G\) minimize \(i_3\) among the \(K_4\)-free graphs of order \(n\), and let \(n\) tend to infinity through any sequence of such graphs. The balanced tripartite construction gives \(c:=I_3\le1/9+O(1/n)\). Our goal is an actual partition of \(V(G)\) into an independent set and a triangle-free set. The argument will use limits of bounded real numbers only. All errors asserted to depend on a vertex are uniform over the vertex set.

\subsection{The information at one vertex}
Write \(c_x=I_3(x)\), \(d_x=\mu(N(x))\) and \(H_x=V(G)\setminus N(x)\), which includes \(x\) itself. By Lemma~\ref{lem:clone}, \(c_x=c+O(1/n)\). We first record the local version of Goodman's identity \cite{goodman}. If a triangle-free subset \(S\) has mass \(h\) and \(k_y=\mu(N(y)\cap S)\), the probability \(i(S)\) that three samples all lie in \(S\) and are independent satisfies
\begin{equation}\label{eq:good}
 i(S)=h^3-3h\int_S k_y\dd(y)+3\int_S k_y^2\dd(y)
     =\frac{h^3}{4}+3\int_S(k_y-h/2)^2\dd(y).
\end{equation}
Indeed, inclusion-exclusion on the three pairs gives the first equality. The term for all three edges vanishes by triangle-freeness. Completing the square gives the second.

Every \(N(x)\) is triangle-free because \(G\) is \(K_4\)-free. Since \(i(S)\le\int_S c_y\dd(y)\), \eqref{eq:good} with \(S=N(x)\) gives \(d_x^3/4\le d_x(c+O(1/n))\). Hence
\begin{equation}\label{eq:localcaps}
 d_x\le 2/3+O(1/n),\qquad
 \mu(I)\le 1/3+O(1/n)\quad\hbox{for every independent set \(I\)}.
\end{equation}
For the second bound, fix \(x\in I\) and take both other samples in \(I\). This gives \(\mu(I)^2\le c_x\).

In a balanced tripartite graph the degree is \(2/3\) in mass units. To measure the shortfall from that value set
\[
 z_x=(2/3-d_x)_+,\quad \varepsilon=\E z,\quad X=\E z^2,\quad
 p=\E d,\quad u=(1/9-c)_+ .
\]
The truncation makes \(z\) nonnegative and changes \(2/3-d_x\) by only \(O(1/n)\), by \eqref{eq:localcaps}. Similarly, \(c_x=1/9-u+O(1/n)\). Let \(Tf(x)=\int_{N(x)} f(y)\dd(y)\). Write \(t_x\) for the ordered edge mass in \(N(x)\). Define
\[
 \Delta_x=d_x^2/2-t_x,\qquad \Delta=\E\Delta_x,\qquad t=\E t_x .
\]
Here \(\Delta_x\ge0\) by weighted Mantel and \(t\) is the ordered triangle density. Measuring the shortfall of an edge count in a neighborhood and summing it over roots is also central to the edge-deficiency method of McKay and Radziszowski \cite[Lemma 1]{mr92}. Also \(p\) stays bounded away from zero, since \(1-c\le3p\) by the union bound on the edges of a sampled triple.

Count the ordered edges in \(H_x\) in two ways. Its mass of ordered pairs is \((1-d_x)^2\), and its mass of nonadjacent pairs is \(c_x\). Alternatively start from all ordered edges, subtract those with each endpoint in \(N(x)\), and add back the edges with both endpoints there. Thus
\[
 (1-d_x)^2-c_x=p-2Td(x)+t_x.
\]
Substituting \(d_x=2/3-z_x+O(1/n)\), \(p=2/3-\varepsilon+O(1/n)\) and \(t_x=d_x^2/2-\Delta_x\) gives
\begin{equation}\label{eq:local}
 2Tz(x)=\varepsilon+u+\tfrac12z_x^2+\Delta_x+O(1/n).
\end{equation}
This identity says that a vertex with a large degree shortfall necessarily sees a considerable amount of degree shortfall among its neighbors. Averaging it, use \(\E Tz=\E(dz)=2\varepsilon/3-X\). Then average \(t_x=d_x^2/2-\Delta_x\) to obtain
\begin{equation}\label{eq:moments}
 \Delta=\varepsilon/3-5X/2-u+O(1/n),\qquad
 t=2/9-\varepsilon+3X+u+O(1/n).
\end{equation}

\subsection{Counting a triangle with an isolated vertex}
The purpose of the next count is to constrain the first two moments \(\varepsilon,X\). Let \(J\) be the probability that three specified positions form a triangle and the fourth misses all three. We can count the triangle in the nonneighbors of the fourth vertex. There is also a way to express \(J\) in terms of its neighbors.
\begin{equation}\label{eq:claw}
 c+J=\E_x\big[(1-d_x)^3+i(N(x))\big].
\end{equation}
To see this, draw four labelled positions and place the edges between them. The number of independent triples of positions equals the number of isolated positions, plus the indicator of an induced claw \(K_{1,3}\), minus the indicator of a triangle with an isolate. Here is a direct check. If there are no edges, both counts are four. For an edge together with two isolates, or a two-edge star with one isolate, the two counts agree. For a three-edge star there is one independent triple and no isolate. If the edges do not all have a common endpoint, there is no independent triple, since the omitted position would have to meet every edge. An isolate in that case is possible only alongside a triangle. Taking expectations and dividing by four proves \eqref{eq:claw}. An isolated root contributes \((1-d_x)^3\), and a root at the center of a claw contributes \(i(N(x))\). This is the kind of neighborhood and complementary-neighborhood double count developed by McKay and Radziszowski \cite[Lemmas 2.1--2.2]{mr}.

For an edge \(xy\) write \(d_{xy}=\mu(N(x)\cap N(y))\). In \eqref{eq:good} for \(S=N(x)\), the internal degree of \(y\) is \(d_{xy}\). The first part of the right-hand side of \eqref{eq:claw} can now be expanded using
\[
 (1-d)^3+d^3/4
 =1/9+\tfrac32(2/3-d)^2+\tfrac34(2/3-d)^3 .
\]
Moreover,
\(\int_{x\sim y}(d_x/2-d_{xy})\dd(x)\dd(y)=\Delta\),
because the two terms integrate to \(\E d_x^2/2\) and \(t\). The mass of the space of ordered edges is \(p\). Cauchy--Schwarz on this space therefore gives
\begin{equation}\label{eq:jlow}
 J\ \ge\ u+\E[(\tfrac32+\tfrac34z)z^2]+3\Delta^2/p-O(1/n).
\end{equation}

For an upper bound use the edge--triangle inequality, a case of the clique inequalities of S\'os and Straus \cite[Theorem 1.2 and its corollary]{ss} and of Fisher and Ryan \cite{fr}. In a \(K_4\)-free graph with arbitrary nonnegative vertex weights, if \(e\) is the ordered edge mass and \(\tau\) the ordered triangle mass, then
\begin{equation}\label{eq:fr}
 \tau\le e^{3/2}/\sqrt6 .
\end{equation}
Here is a short proof that also explains why weights are convenient. Ignore isolated and zero-weight vertices. For two nonadjacent vertices with weights \(a,b\), keeping all others fixed, both \(e\) and \(\tau\) are affine in \(a,b\), since no edge or triangle uses both vertices. The two coefficients of \(a,b\) in \(e\) are positive. The nonnegative ways to keep \(e\) fixed therefore form a closed segment, at each endpoint of which one weight vanishes. Move to an endpoint at which \(\tau\) does not decrease. We do not constrain the total weight during this operation. Iterating leaves a clique of at most three vertices. For three weights \(a,b,c'\), \eqref{eq:fr} reduces to \(ab+bc'+c'a\ge3(abc')^{2/3}\), the arithmetic--geometric mean inequality. Smaller cliques have no triangle. This support-reduction argument is related to the weight transfers of Motzkin and Straus \cite{ms} and S\'os and Straus \cite{ss}.

Apply \eqref{eq:fr} inside \(H_x\). There the ordered edge mass is
\[
 e_x=(1-d_x)^2-c_x=z_x(z_x+2/3)+u+O(1/n).
\]
Both \(e_x\) and \(z_x(z_x+2/3)\) belong to \([0,1]\). On that interval the derivative of \(s^{3/2}/\sqrt6\) is at most \(2/3\). Counting \(J\) with its isolate fixed gives
\[
 J\le \E(e_x^{3/2}/\sqrt6)
 \le \tfrac23u+\E[(z(z+2/3))^{3/2}]/\sqrt6+O(1/n).
\]
Compare this with \eqref{eq:jlow}. With \(h=2/3\), put
\[
 f(v)=\tfrac32v+\tfrac34v^2-(v+h)\sqrt{v(v+h)}/\sqrt6 .
\]
The result is
\begin{equation}\label{eq:jboth}
 \E[z f(z)]+u/3+3\Delta^2/p\le O(1/n).
\end{equation}

\begin{lemma}[A restriction on the moments]\label{lem:mom}
Along every sequence of the extremizers above, \(\limsup\varepsilon\le1/64\).
More precisely, if \(\varepsilon\to e>0\) and \(X/\varepsilon\to r\) along a subsequence, then \(e\ge1/72\) and \(r\ge1/64\) cannot hold together.
\end{lemma}
\begin{proof}
The function \(f\) is convex on \([0,\infty)\), as proved in Appendix~\ref{sec:scalar}. Give vertex \(x\) probability \(z_x\mu(x)/\varepsilon\). The new mean of \(z\) is \(X/\varepsilon\), so Jensen's inequality gives \(\E[z f(z)]\ge\varepsilon f(X/\varepsilon)\). Along the subsequence in the statement, pass to a further subsequence on which \(u,\Delta\) have limits \(U,\delta\). Equations~\eqref{eq:moments} and \eqref{eq:jboth} imply
\begin{equation}\label{eq:limitmom}
 \delta+U=e(\tfrac13-\tfrac52r),\qquad
 ef(r)+U/3+3\delta^2/(2/3-e)\le0 ,
 \qquad \delta,U\ge0.
\end{equation}
The elementary one-variable estimate in Appendix~\ref{sec:scalar} shows that \(e\ge1/72\) forces \(r<1/64\). Finally \(X\ge\varepsilon^2\), and \(X/\varepsilon\le2/3\) whenever \(\varepsilon>0\). Any limit of \(\varepsilon\) greater than \(1/64\) would give a subsequence contradicting the preceding conclusion.
\end{proof}

\subsection{Giving extra weight to vertices of low degree}
We now use the local information in \eqref{eq:local}. Put
\[
 d\nu(x)=(1+24z_x)d\mu(x),\qquad W=\nu(V)=1+24\varepsilon .
\]
The \(\nu\)-degree of \(x\) is \(d_x+24Tz(x)\). By \eqref{eq:local} it is at least \(2/3+12\varepsilon-z_x+6z_x^2-O(1/n)\). Completing the square, the minimum \(D\) of the \(\nu\)-degrees therefore satisfies
\begin{equation}\label{eq:mindeg}
 D\ \ge\ 5/8+12\varepsilon-O(1/n).
\end{equation}
Let \(I\) be an independent set of maximum \(\nu\)-mass, and put \(M=\nu(I)\). The common neighborhood of any edge is independent, and the average of its \(\mu\)-mass over a uniform ordered edge is \(t/p\). Because \(\nu\ge\mu\), \(M\ge t/p\). By \eqref{eq:moments} and \(X\ge\varepsilon^2\),
\[
 t-(1/3-\varepsilon)p=3X+u-\varepsilon^2+O(1/n)\ge-O(1/n).
\]
Thus \(M\ge1/3-\varepsilon-O(1/n)\), whereas \(2W-3D\le1/8+12\varepsilon+O(1/n)\). Lemma~\ref{lem:mom} gives
\begin{equation}\label{eq:sixmargin}
 M>2W-3D\qquad\hbox{for all sufficiently large \(n\)}.
\end{equation}
Indeed the limiting lower bound for the gap is \(5/24-13/64=1/192>0\).

We adapt the Bootstrapping Lemma of Lyle \cite[Sections 3 and 5.1]{lyle} to this particular measure. Suppose \(V\setminus I\) contains a triangle with corners \(v_1,v_2,v_3\). If each of its three edges has a common neighbor in \(I\), select one witness \(w_{ij}\) for each edge \(v_iv_j\). The witnesses are distinct, since a vertex seeing all three corners would give a \(K_4\).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[every node/.style={font=\small}]
\coordinate (a) at (-.92,-.48); \coordinate (b) at (.92,-.48); \coordinate (c) at (0,1.10);
\coordinate (d) at (0,-1.34); \coordinate (e) at (1.40,.97); \coordinate (f) at (-1.40,.97);
\draw[thick,ink] (a)--(b)--(c)--cycle;
\draw[ink] (a)--(d)--(b) (b)--(e)--(c) (c)--(f)--(a);
\foreach \pt/\la in {a/1,b/2,c/3} \node[circle,draw=ink,fill=ink,text=white,inner sep=1.9pt] at (\pt) {\(v_{\la}\)};
\foreach \pt/\la in {d/12,e/23,f/31} \node[circle,draw=ink,fill=white,inner sep=1.5pt] at (\pt) {\(w_{\la}\)};
\end{tikzpicture}
\caption{The three open vertices belong to \(I\). A vertex seeing \(v_1\) and \(v_2\) must miss both \(v_3\) and \(w_{12}\). This is the six-vertex configuration in Lyle's argument.}
\label{fig:six}
\end{figure}

Any vertex in \(I\) sees none of the witnesses and at most two corners. Any other vertex sees at most four of the six. Indeed, if it sees at most one corner the bound is immediate, and if it sees two corners, it must miss their common witness by \(K_4\)-freeness. Summing the six \(\nu\)-degrees, vertex by vertex, gives \(6D\le2M+4(W-M)\), contrary to \eqref{eq:sixmargin}.

Some edge of the outside triangle must therefore have endpoints with disjoint neighborhoods inside \(I\). One endpoint, say \(v\), sees at most \(M/2\) of \(I\) in \(\nu\)-mass. The set \(I\) is maximal by inclusion since all weights are positive. Choose \(w\in I\cap N(v)\). The union \(N(v)\cup N(w)\) misses at least \(M/2\) of \(I\), since \(w\) has no neighbors in \(I\). Consequently the common neighborhood of \(v,w\) has mass at least \(2D-W+M/2\). This common neighborhood is independent, so
\begin{equation}\label{eq:largeI}
 M\ge 4D-2W\ge1/2-O(1/n).
\end{equation}

To see why this is too large, return to the original vertex weights. Put \(a=\mu(I)\) and \(s=\int_I z\dd\), so \(M=a+24s\). By \eqref{eq:localcaps} and \eqref{eq:largeI}, \(s\ge1/144-O(1/n)\). For \(x\in I\), \eqref{eq:local} and \(N(x)\subseteq V\setminus I\) give \(\varepsilon/2-O(1/n)\le Tz(x)\le\varepsilon-s\). Thus \(\varepsilon\ge2s-O(1/n)\). One more Cauchy--Schwarz inequality, applied to \(z\) and \(1+\ind_I\), gives
\[
 (\varepsilon+s)^2\le X(1+3a).
\]
If \(I\) missed a triangle for arbitrarily large \(n\), take a subsequence on which \(\varepsilon,X,s,a\) converge. Denote the limits of \(\varepsilon,s,X/\varepsilon\) by \(e,s_0,r\). We have \(s_0\ge1/144,\ e\ge2s_0\) and \(\lim a\le1/3\). It follows that
\[
 e\ge1/72,\qquad
 r\ge\frac{(e+s_0)^2}{2e}\ge \frac94s_0\ge1/64.
\]
The middle inequality follows by expanding \((e-2s_0)(e-s_0/2)\ge0\). This contradicts Lemma~\ref{lem:mom}. Hence \(I\) meets every triangle for all large \(n\).

The choice of \(24\) can now be explained. With general weights \(1+Lz\), completing the same square gives \(D\ge2/3-1/L+L\varepsilon/2-O_L(1/n)\). The argument leading to \(M\ge4D-2W\) would force \(s\ge1/(3L)-4/L^2-O_L(1/n)\). This lower bound is maximized at \(L=24\).

\subsection{From the partition to the exact minimum}
Put \(B=V\setminus I\) and \(m=|B|\). The induced graph on \(B\) is triangle-free and \(m\ge(2/3-o(1))n\). Let \(T_2(m)\) be the balanced complete bipartite graph on \(m\) vertices. If \(i_3(G[B])>i_3(T_2(m))\), replacing \(B\) by \(T_2(m)\) and joining all of it to \(I\) would strictly improve the original extremizer. Indeed the resulting graph is tripartite and its independent triples are precisely those lying within \(I\) or within the replacement. Thus \(i_3(G[B])\le i_3(T_2(m))\).

We include the elementary comparison behind the triangle-free result of Goodman and Lorden \cite{goodman,lorden}. In a triangle-free graph on \(m\) vertices with \(e_B\) edges and integer degrees \(k_v\), inclusion-exclusion gives
\[
 i_3=\binom m3-(m-2)e_B+\sum_v\binom{k_v}{2}.
\]
Every edge lies in \(m-2\) triples, and two edges in one triple meet at a vertex. Since \(\sum_v k_v=2e_B\), this is a constant depending only on \(m\), plus \(\tfrac12\sum_v(k_v-(m-1)/2)^2\). In \(T_2(m)\) every summand in that sum is at most one. The same sum in \(G[B]\) is consequently at most \(m\). Each vertex in \(B\) has degree at least \((m-1)/2-\sqrt m>2m/5\) for large \(m\). Lemma~\ref{lem:tools} makes \(B\) bipartite. Together with \(I\) we now have three independent parts.

If their sizes are \(b_1,b_2,b_3\), the independent triples within parts already contribute \(\sum_j\binom{b_j}{3}\). This is minimized by making the three sizes as equal as possible. Indeed, moving one vertex from a part of size \(b\) to a part of size \(a\le b-2\) lowers the sum by \(\binom{b-1}{2}-\binom a2\). For large \(n\), if the largest and smallest parts differ by at least two, the first such move strictly decreases the sum. The balanced complete tripartite graph attains the bound. Equality in an extremal graph therefore requires balanced sizes and no independent triple meeting two or three parts, and these conditions suffice. Equivalently, the deleted cross edges must form a matching between each pair of parts, and no triangle of deleted edges may meet all three parts. This proves Theorem~\ref{thm:triples}. \hfill\(\square\)

\appendix
\section{The scalar estimate for triples}\label{sec:scalar}
\setlength{\abovedisplayskip}{6pt plus 1pt minus 1pt}
\setlength{\belowdisplayskip}{6pt plus 1pt minus 1pt}
We verify the two assertions about \(f\) used in Lemma~\ref{lem:mom}.

\paragraph{Convexity.}
For \(h=2/3\) and \(v\ge0\), rationalizing gives
\[
 (v+h)\sqrt{v(v+h)}
 =(v+h)(v+h/2)-\frac{h^2}{2}
       \left(1+\sqrt{\frac{v}{v+h}}\right)^{-2}.
\]
To check this, put \(s=\sqrt{v/(v+h)}\). The difference between the product on the right and the radical on the left is \((v+h)^2(1-s)^2/2=h^2/[2(1+s)^2]\). It follows that \(f\) is a quadratic with positive leading coefficient \(3/4-1/\sqrt6\), plus a positive multiple of \((1+\sqrt{v/(v+h)})^{-2}\). The map \(v\mapsto v/(v+h)\) is concave and increasing. Its square root is also concave, and \(w\mapsto(1+w)^{-2}\) is convex and decreasing. Composing the latter with a concave function gives a convex function. The decrease reverses the concavity inequality and then convexity bounds the value at the average. Thus \(f\) is convex, including at \(v=0\) by continuity.

\paragraph{Excluding simultaneous large moments.}
Assume \eqref{eq:limitmom} with \(e\ge1/72\), and put \(p_0=2/3-e>0\). We have \(3e/p_0\ge3/47>1/16\). Let \(A=\delta+U=e(1/3-5r/2)\). Since \(r\ge0\), \(0\le\delta\le A\le e/3\). Consequently
\[
 A^2-\delta^2=U(A+\delta)\le 2eU/3,\qquad
 U/3+3\delta^2/p_0\ge \frac{A^2}{16e}.
\]
For the second inequality, \(3\delta^2/p_0\ge\delta^2/(16e)\), while \((A^2-\delta^2)/(16e)\le U/24\). Dividing the second part of \eqref{eq:limitmom} by \(e\) gives
\begin{equation}\label{eq:scalar}
 f(r)+\tfrac1{16}(\tfrac13-\tfrac52r)^2\le0.
\end{equation}
Since \(A\ge0\), we have \(r\le2/15\). Put \(b=\sqrt r<1/2\). The radical subtracted in \(f(b^2)\) is
\[
 \frac29 b(1+3b^2/2)^{3/2}
 \ \le\ \frac29 b(1+3b^2/2)(1+3b^2/4),
\]
by \(\sqrt{1+t}\le1+t/2\) for \(t\ge0\). Substituting this upper bound and expanding the remaining square gives the following explicit lower bound for the left-hand side of \eqref{eq:scalar}.
\begin{align*}
 &\tfrac1{144}-\tfrac29 b+\tfrac{67}{48}b^2-\tfrac12 b^3
               +(\tfrac{73}{64}-\tfrac14 b)b^4\\
 &\hspace{1em}=
  \frac{(8b-1)(24b-1)}{144}
     +b^2(b-\tfrac14)^2+\frac{b^4(9-16b)}{64}.
\end{align*}
For \(1/8\le b<1/2\) the first two terms are nonnegative and the third is positive. This contradicts \eqref{eq:scalar}. Hence \(r<1/64\), as required.

\end{document}